\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,microtype}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,array,tikz}
\definecolor{deep}{HTML}{103947}
\definecolor{sea}{HTML}{006760}
\definecolor{rust}{HTML}{A84428}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdfauthor={Enyan Li},
 pdftitle={Sardines on a Lattice II - Life in a Narrow Channel}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\w}[1]{\mathtt{#1}}

\newcommand{\project}{\href{https://github.com/williamarendt/sardines-on-a-lattice}{\texttt{github.com/williamarendt/sardines-on-a-lattice}}}
\newcommand{\subhead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\nobreak\smallskip\noindent\ignorespaces}

\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\Sg}{\sigma}
\newcommand{\len}{\mathcal L}

\newcommand{\code}[1]{\texttt{#1}}

\begin{document}
\thispagestyle{plain}
\noindent{\color{rust}\sffamily\small\bfseries SARDINE CELLULAR AUTOMATA\quad / \quad PAPER II}\par
\vspace{7pt}
\noindent{\color{deep}\fontsize{30}{35}\selectfont\bfseries Sardines on a Lattice II\par}
\noindent{\color{deep}\Large Life in a Narrow Channel\par}
\vspace{9pt}
\noindent{\sffamily\large\bfseries Enyan Li}\par
\nobreak\vspace{1.5pt}
\noindent{\small\sffamily East China Normal University, Shanghai\quad
\href{mailto:lienyan6@gmail.com}{lienyan6@gmail.com}}\par
\smallskip\noindent{\color{sea}\rule{\linewidth}{0.7pt}}
\begin{abstract}
Cut a ring of cells at a single bond. How long can the motion survive? We study the two nearest-neighbour Sardine Cellular Automata up to reflection. On rings the two rules have identical fixed points and identical basins of those points. Their least time periods, over all ring sizes, omit respectively $\{2,5,6\}$ and $\{2\}$. A finite graph calculation determines every admissible ring size for each period through twelve. In particular, time period twelve forces least spatial period $60$ or $168$ on a ring. On the infinite line the patterns can meet at a stationary interface. For either rule, if even one site eventually stops changing, every site does. On a finite interval, absorption, retention and reflection all force every orbit to settle in linear time. We determine the fixed configurations and give the exact worst settling time for the constant table.
\end{abstract}
\begingroup\small
\noindent{\sffamily\bfseries\color{sea}Research process}\enspace
Enyan Li proposed the model, formulated the questions and directed the investigation. The series began with exploratory sessions using ChatGPT 6.3 Astra. For this paper ChatGPT, including Codex, developed much of the analysis and contributed proof drafts, code, experiments and writing.
\par\endgroup

\section{Cutting the ring}\label{sec:cut}
Place nineteen cells in a row and occupy the sites marked by ones in
$\w{1110011100110011000}$. Join the ends. Under the rule $G$ below, the first return takes 817 ticks. Cut the bond between the last cell and the first. With three different treatments of escaping signals the same word comes to rest in 22, 21 and 21 ticks.

\begin{figure}[htbp]
\centering
\includegraphics[width=.88\linewidth]{cut.png}\par
\smallskip
\makebox[.88\linewidth]{\hbox to .201\linewidth{\hfil Ring\hfil}\hfil
\hbox to .201\linewidth{\hfil Absorb\hfil}\hfil
\hbox to .201\linewidth{\hfil Retain\hfil}\hfil
\hbox to .201\linewidth{\hfil Reflect\hfil}}
\caption{The same nineteen sites from time 0 to 26, read downwards. Dark cells are occupied. Green marks the first stationary row. The ring is still moving.}
\label{fig:cut}
\end{figure}
\noindent{\small\sffamily\color{sea}\textbf{Code and experiments}\quad\project}\par
\clearpage
\subsection{Two direction tables and the boundary conventions}
A configuration assigns a bit $x_i$ to each site. Work on $\Z$, on the labelled ring $\Z/n\Z$ with $n\ge3$, or on $[1,n]\cap\Z$ with $n\ge2$. Time is discrete. Using the old configuration, each site counts its occupied neighbours on the left and right. An occupied site sends a signal in the direction selected by its count. At count zero it stays, and an empty site of count zero gives birth. All signals and births arrive together. One arrival suffices and multiple arrivals merge.

There are four choices of directions at counts one and two. Reflecting space reverses both choices, leaving the following two representatives. We write $\Sg x$ for the left shift, $(\Sg x)_i=x_{i+1}$.
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
Rule & Count 0, occupied & Count 1 & Count 2 & Table type\\
\midrule
$G$ & stay & left & right & bijective\\
$U$ & stay & left & left & constant\\
\bottomrule
\end{tabular}
\end{center}
The ring wraps both the count and the move. For an interval, an exterior neighbour always counts as empty. An escaping signal is discarded (\textup{\scshape A0}), stays at its source (\textup{\scshape ST0}), or takes the opposite step (\textup{\scshape R0C}). Only the left endpoint can send outwards for the two displayed tables. Thus the conclusions allow different choices at the two ends. Reflect the interval and exchange its boundary data when using the reflected tables.

Put $(u,v,w,z,s)=(x_{i-2},x_{i-1},x_i,x_{i+1},x_{i+2})$. On the line and ring,
\begin{align}
 (Gx)_i &= (\neg v\land\neg z)\lor \bigl(z\land(w\oplus s)\bigr)\lor (u\land v\land w),\label{eq:G}\\
 (Ux)_i &= (\neg v\land\neg z)\lor \bigl(z\land(w\lor s)\bigr).\label{eq:U}
\end{align}
The first term covers zero counts. The second records an arrival from the right. Only $G$ admits an arrival from the left. On an interval extend by zeros and add the retained or reflected contribution, if any, to site 1 or 2. Nearest-neighbour sensing thus gives a map of radius two.

\subsection{From strips to channels}
Paper~I \cite{I} obtained \eqref{eq:G} on column-constant configurations of square rule 3240. The occupied sources there see counts $2,5,8$, whose horizontal displacements are $0,-1,1$. An empty column fills spontaneously precisely when both neighbours are empty. Hence copying a word along columns intertwines the two updates. The example in Figure~\ref{fig:cut} realizes the width-19 period in Table~4 of that paper.

We ask which words can recur, and how much space a given time period needs. Overlap graphs have long been used to encode local constraints in cellular automata \cite{McI,Epp}. We use them in two directions, first closing a short strip in time and then extending it in space. The distinction between periodicity in time alone and joint periodicity also arises in the study of surjective automata \cite{DLM}. The present maps miss entire cylinders, as Lemma~\ref{lem:four} will show. For experimental comparisons of boundary conditions see LuValle \cite{Luv}.
\clearpage
\section{The same fixed points and the same basins}\label{sec:basins}
On a ring or a line call a set \emph{independent} if no two of its sites are adjacent. A maximal independent set is an independent set whose unoccupied sites all have an occupied neighbour. A \emph{gap} below counts zeros between consecutive ones.

\begin{proposition}\label{prop:fix}
On $\Z$, $Gx=x$ precisely when $x$ avoids $\w{000}$ and $\w{011}$. For $U$ the forbidden words are $\w{000},\w{011},\w{110}$. On a ring both fixed sets consist of the full configuration and the cyclic concatenations of $\w{10}$ and $\w{100}$.
\end{proposition}
\begin{proof}
The middle of $\w{000}$ fills. For $G$, the first one of $\w{011}$ survives only if the bit after the pair is zero, in which case the second one disappears. Conversely a zero in a word avoiding both patterns neither gives birth nor receives a signal. A one with a zero on its left is isolated, and a one with another one on its left is preceded by two ones. Both persist by \eqref{eq:G}.

For $U$, $\w{011}$ fills its first zero and $\w{110}$ loses its last one. In their absence any adjacent pair forces the entire line to be full. All remaining candidates for either rule on a ring are independent, since $\w{11}$ forces ones arbitrarily far to the left for $G$. Among independent words precisely the maximal ones are fixed.
\end{proof}

The asymmetry on $\Z$ is real. A left half-line of ones followed by an alternating tail, as in $\cdots\w{111101010}\cdots$, is fixed for $G$ alone.

\begin{theorem}\label{thm:basin}
On a ring a first visit to a fixed point occurs at time zero, at time one, or never. For each fixed point the two rules have exactly the same basin. The union of the basins consists of the two constant words and the cyclic concatenations of
\[
                       \w{10},\qquad\w{100},\qquad\w{1000}.
\]
\end{theorem}
\begin{proof}
Every occupied run of length at least two produces adjacent arrivals. For $U$ the run shifts left. For $G$ a pair shifts left, a triple has adjacent arrivals at its last two sites, and a longer run has at least two adjacent interior sources moving right. A mixed input stays mixed. Indeed, if $S$ is the occupied set, its closed neighbourhood has more than $|S|$ sites, permits no births, and receives at most $|S|$ distinct arrivals. At least one signal arrives somewhere.

An independent image must therefore come from an independent input. All original ones stay. Each remaining zero has an original occupied neighbour, so the independent image is already fixed. In a nonempty independent input a gap of $g$ zeros produces $(g-2)_+$ consecutive births. The result is independent exactly when every gap has length at most three. Both rules act identically there. Finally the full state has just the two constant predecessors, and the empty state has none.
\end{proof}
\clearpage
\subsection{Counting the basins}
For a set of positive block lengths $D$, put $P_D(z)=\sum_{d\in D}z^d$. Let $C_D(n)$ count cyclic words on $n$ labelled sites tiled by the blocks $10^{d-1}$, $d\in D$. We use
\begin{equation}\label{eq:tiles}
 C_D(n)=[z^n]\,\frac{zP_D'(z)}{1-P_D(z)}.
\end{equation}
Indeed, choose the block covering site zero and one of its $d$ offsets, then tile the remaining linear segment. Every nonempty word counted this way determines its own block boundaries. Thus the number of fixed points and the number of inputs that will ever settle are
\[
  1+C_{\{2,3\}}(n),\qquad 2+C_{\{2,3,4\}}(n).
\]
For example, on nineteen sites only 1,427 of 524,288 words ever settle. Of these, 210 are fixed already. Let $\lambda>1$ satisfy $\lambda^{-2}+\lambda^{-3}+\lambda^{-4}=1$. The fraction that settle is asymptotic to $(\lambda/2)^n$. To see this, the smallest positive pole in \eqref{eq:tiles} is $r=1/\lambda$. Equality in the triangle inequality on $|z|=r$ forces the phases of $z^2,z^3,z^4$ all to be zero, so the pole is unique on that circle. Its principal part is $1/(1-z/r)$.

\begin{proposition}\label{prop:fib}
Let $C$ be a mixed fixed point. Mark every one of $C$ whose two flanking gaps each have length one. If the marked sites form runs of lengths $a_1,\ldots,a_s$ in the cyclic list of ones, with some site unmarked, the size of the basin of $C$, including $C$, is
\[
                        \prod_{j=1}^s F_{a_j+2},
\]
where $F_0=0$, $F_1=1$ are the initial Fibonacci numbers. If all $m$ ones are marked, the answer is $F_{m-1}+F_{m+1}$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:basin} every predecessor is a subset of $C$. A deleted one is restored by birth. Across a gap of length two each endpoint uniquely protects a neighbouring zero from birth, so neither endpoint can be deleted. Across a gap of length one we may delete at most one endpoint. Thus we choose nonconsecutive marked sites in each run. Splitting on the first site gives the Fibonacci recursion. In the all-marked case, splitting at a specified site of the cycle gives the stated sum, including $m=2$ by direct inspection.
\end{proof}

\subhead{Two extremes}
On twelve sites the fixed words $(\w{100})^4$ and $(\w{10})^6$ have basins of sizes $1$ and $18$. Deleting the first one of $\w{101010101010}$ leaves $\w{001010101010}$ and the missing one returns in a single tick. No amount of waiting can repair an initial state outside that basin.
\clearpage
\section{The constant table}\label{sec:U}
We first isolate a local restriction common to both rules and all the domains.

\begin{lemma}\label{lem:four}
No one-step image contains $\w{0000}$. On an interval this is true even after adjoining a single zero at each end.
\end{lemma}
\begin{proof}
Suppose four consecutive outputs are zero. The two middle inputs are actual sites. If one were occupied, its signal would land within these four positions. The only possible escape is from the left endpoint under absorption. That move requires an occupied second site, whose signal stays within the four positions. Thus both middle inputs are zero. To suppress births at both, the two outer inputs must be occupied. The rightmost of the four now has an empty left neighbour. It stays or moves left, a contradiction.
\end{proof}

\begin{theorem}\label{thm:U}
Every ring orbit of $U$ enters its cycle within $4n$ steps. On a ring or on $\Z$, every temporally periodic configuration is fixed or is translated one cell left at each tick. The moving words are spatially periodic, with occupied runs of length at least two and gaps of length one or two.
\end{theorem}
\begin{proof}
On a ring let $B$ count ones and $R$ count occupied runs, with $R=0$ on constant words. Moving signals have distinct targets. They cannot hit stationary isolated ones, and births cannot meet signals. Runs do not split. Thus $2B-R$ never decreases and increases strictly at any birth or merger of runs. Without births the gaps are at most two. If isolated ones and longer runs coexist, choose an isolated one followed to its right by a longer run with only zeros between. Within two ticks that run catches it, unless a birth or merger occurs first. Otherwise we already have a fixed word or a rigid shift. The potential lies between $0$ and $2n$.

Now let a configuration on $\Z$ have time period $p$. With no adjacent pair it is fixed by the independent-image argument. Each pair moves left at unit speed. If pairs had a rightmost member, its right end would move exactly one step left. No pair can form farther right, since isolated ones stay and Lemma~\ref{lem:four} excludes adjacent births. This contradicts periodicity. Hence pair starts are unbounded to the right. If a pair starts at $a$, another starts at $a-p$ in the same row. Some residue class contains arbitrarily large starts, so it consists entirely of starts.

In the frame moving left one site per tick these pairs are permanent. Choose starts $3p$ apart in that class and partition the line at them. The update in this frame is $\Sg^{-1}U$ and uses offsets $-2,-1,0,1$. Each block starts with two permanent ones and sees a one just beyond its right end. The first pair persists under wrapping too, and all other sites see the same inputs. The block thus evolves exactly as on its own ring. All blocks freeze in this frame within $12p$ steps by the ring bound. Temporal periodicity in the original frame then gives $Ux=\Sg x$ from the outset. Hence $\Sg^p x=x$ and the ring classification applies.
\end{proof}
For each $p\ge3$, the word $1^{p-1}0$ has least time period $p$. A word of spatial period two is constant or alternating and hence fixed. Thus the possible periods on an $n$-ring are one and the divisors of $n$ greater than two. Over all sizes $U$ omits only period two.
\clearpage
\section{A graph for a prescribed clock}\label{sec:graph}
For $G$ a single run can break up. Instead of bounding a trajectory's lifetime, fix its desired period $p$. We first impose $G^p x=x$, allowing shorter periods. We will keep the time origin and all spatial coordinates. In particular a translated word usually counts as another state.

\subsection{Closing a strip in time}
Write $f$ for the right side of \eqref{eq:G}. A direct overlap test for $G^p x=x$ uses words of length $4p+1$. At $p=12$ this gives $2^{49}$ candidate words. The following construction uses only $2^{13}$ initial words, followed by an enumeration of short closed walks.

For each binary word on sites $-6,\ldots,6$ compute the five central sites at times zero, one and two. During each update discard two sites at both ends where the necessary input is unavailable. Record the triple $(a,b,c)$ of five-bit rows. Distinct triples form the edges
\[
                    (a,b)\longrightarrow(b,c)
\]
of a directed graph $T$. There are 446 such triples. A length-$p$ closed walk in $T$ with specified origin gives a stack $W$ of $p$ rows and five columns. The row indices are cyclic, even for $p=1,2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.37cm,y=-.37cm]
\foreach \y/\b in {0/6,1/4,2/2}{
 \foreach \x in {-\b,...,\b}{
   \filldraw[draw=white,fill=deep!13](\x,\y) rectangle ++(1,1);}
 \foreach \x in {-2,...,2}{\filldraw[draw=white,fill=sea!68](\x,\y) rectangle ++(1,1);}
}
\foreach \y/\name in {0/a,1/b,2/c}{\node[left] at(-6.3,\y+.5){$\name$};}
\node[below,font=\small] at(.5,3.3){A three-row test};
\draw[->,thick,color=deep] (8.2,1.5)--(11.1,1.5);
\begin{scope}[shift={(13,-1)}]
\foreach \i in {0,...,4}{
 \filldraw[draw=white,fill=rust!64](0,\i)rectangle ++(1,1);
 \foreach \x in {1,2,3}{\filldraw[draw=white,fill=deep!65](\x,\i)rectangle ++(1,1);}
 \filldraw[draw=white,fill=sea!62](4,\i)rectangle ++(1,1);}
\draw[rust,thick] (0,-.1)--(0,-.45)--(4,-.45)--(4,-.1);
\draw[sea,thick] (1,5.1)--(1,5.45)--(5,5.45)--(5,5.1);
\node[above] at(2,-.45){$L(W)$};
\node[below] at(3,5.45){$R(W)$};
\draw[->,color=deep] (5.5,4.6) .. controls (7,5) and (7,0) .. (5.5,.4);
\node[right,font=\small] at(6.7,2.5){time modulo $p$};
\end{scope}
\end{tikzpicture}
\caption{Each central row has five cells. A stack gives a directed edge from its first four columns to its last four. Colours indicate positions, independent of the bits.}
\end{figure}

\subsection{Extending the strip in space}
For every such $W$, draw a directed edge from $L(W)$ to $R(W)$ as in the figure. Repeatedly remove vertices of zero indegree or zero outdegree, with all incident edges. Call the resulting graph $\D_p$.

\begin{lemma}\label{lem:paths}
Bi-infinite paths in $\D_p$ correspond bijectively to words on $\Z$ fixed by $G^p$. Specifying an $n$-periodic path gives exactly a labelled $n$-ring word fixed by $G^p$.
\end{lemma}
\begin{proof}
An actual trajectory provides every required triple, and a bi-infinite path survives pruning. Conversely, overlapping stacks determine one array. At each site the next central bit is $f$ of the five bits in the row above, because that equality holds in every recorded triple. It holds also across the time seam. The initial row determines all remaining rows, so it determines the path. The construction commutes with spatial shifts.
\end{proof}
\clearpage
\subsection{Removing shorter clocks}
The \emph{order} of a vertex is the least positive cyclic row shift fixing its $p$-by-four array. For a general rule, orders could differ along a path. The following equality is a checked property of $G$ for the stated range.

\begin{proposition}[Finite calculation]\label{prop:census}
For $1\le p\le12$, every edge of $\D_p$ has endpoints of equal order. Let $\E_p$ be its induced graph on vertices of order $p$. The numbers of vertices and edges, and the sizes of its strongly connected components containing cycles, are given in Table~\ref{tab:census}.
\end{proposition}
\begin{table}[htbp]
\centering\small
\caption{The initial count is the number of ordered stacks before spatial pruning. Entries $v/e$ count vertices and edges. A superscript in parentheses denotes multiplicity.}
\label{tab:census}
\begin{tabular}{@{}rrrrl@{}}
\toprule
$p$ & Initial & $\D_p$ & $\E_p$ & Cyclic component sizes in $\E_p$\\
\midrule
1 & 13 & 9/13 & 9/13 & $1,5$\\
2 & 13 & 9/13 & 0/0 & none\\
3 & 28 & 12/16 & 3/3 & $3$\\
4 & 129 & 57/73 & 48/60 & $4,44$\\
5 & 468 & 9/13 & 0/0 & none\\
6 & 1,612 & 12/16 & 0/0 & none\\
7 & 4,920 & 16/20 & 7/7 & $7$\\
8 & 15,417 & 385/449 & 328/376 & $328$\\
9 & 51,076 & 21/25 & 9/9 & $9$\\
10 & 173,848 & 29/33 & 20/20 & $5^{(2)},10$\\
11 & 587,985 & 31/35 & 22/22 & $11^{(2)}$\\
12 & 1,964,880 & 480/508 & 420/432 & $60^{(3)},168$\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}
For each starting vertex $s$ of $T$, set $B_0=\{s\}$ and let $B_{j+1}$ be all predecessors of $B_j$. Starting at $s$ with $p$ steps left, follow every edge whose target belongs to $B_{p-1}$, then every edge into $B_{p-2}$, and so on. Each closed walk occurs once. Form the two overlapping endpoints of each stack and discard edges whose source has no predecessor or whose target has no successor until the edge list stops changing. Test the divisors of $p$ in increasing order to obtain both endpoint orders. The two orders agree for every remaining edge. Keep order $p$ and intersect forward and backward reachability from each unassigned vertex to find its component. Section~\ref{sec:verify} supplies the encoding, independent checks and data.
\end{proof}

By the equality of orders, every bi-infinite path has constant order. This is the least time period of its initial row, since a time shift fixes the whole array exactly when it fixes every four-column window. In particular $\E_p$ describes \emph{least} time period $p$. If $A_p$ is its adjacency matrix, the number of labelled words with this period on the $n$-ring is
\begin{equation}\label{eq:trace}
                            N_p(n)=\tr(A_p^n).
\end{equation}
A closed walk has a specified starting vertex. Dividing by $p$ counts temporal orbits.
\clearpage
\section{The exceptional clock at twelve}\label{sec:twelve}
Our preliminary computations in Paper~I found a sixty-site example. A search over ring sizes alone leaves two questions. Could a shorter ring work? Could the same clock survive without any spatial period?

\begin{theorem}\label{thm:twelve}
A configuration of least time period twelve under $G$ on $\Z$ has exactly one of the following forms.
\begin{enumerate}
\item It has least spatial period 60 or 168.
\item It has a left tail of least spatial period 168 and a right tail of least spatial period 60. Up to spatial translation there are exactly twelve such configurations. Advancing time cycles through all twelve.
\end{enumerate}
On a labelled ring the count is
\begin{equation}\label{eq:count12}
               N_{12}(n)=180\,\mathbf1_{60\mid n}+168\,\mathbf1_{168\mid n}.
\end{equation}
\end{theorem}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=stealth, x=1cm,y=1cm]
\node[circle,draw=deep,thick,minimum size=1.09cm,text=deep] (a) at (0,0) {168};
\draw[->,thick,deep] (a.160) arc (160:115:.545);
\foreach \y/\lbl in {1.14/1,0/2,-1.14/3}{
 \node[circle,draw=sea,thick,minimum size=.87cm,text=sea] (b\lbl) at(5.5,\y) {60};
 \draw[->,thick,sea] (b\lbl.35) arc(35:-12:.435);
 \draw[->,deep,semithick] (a)--node[fill=white,inner sep=1.7pt,sloped,font=\small] {4 paths of length 7} (b\lbl);
}
\node[align=left,text=deep,font=\small] at(9.35,0) {Each circle is a spatial cycle.\\The arrows run from left to right.\\A path can change cycles once.};
\end{tikzpicture}
\caption{The order-twelve graph. The twelve connecting paths use 72 internal vertices.}
\label{fig:twelve}
\end{figure}

\begin{proof}
Here is the remaining finite check on $\E_{12}$. Each cyclic component has as many internal edges as vertices and is a simple directed cycle. From the 168-cycle follow each edge leaving the cycle. There are twelve. Each leads through six vertices of indegree and outdegree one, then enters a 60-cycle. These paths are internally disjoint, enter each small cycle four times, and account for every other vertex and edge:
\[
             168+3\cdot60+12\cdot6=420,\qquad
             168+3\cdot60+12\cdot7=432.
\]
Rotating all rows by one step permutes the twelve paths in a single cycle. These tests use the edge list of Proposition~\ref{prop:census}.

A bi-infinite path either stays on one cycle or crosses one of the twelve bridges. In the latter case the two tails are forced. Putting the departure vertex at site zero fixes the translation. A smaller spatial period on a tail would also repeat its twelve time rows sufficiently far from the join, by locality, contradicting the simple cycle length. The same argument on an entire cycle gives its least spatial period. Only paths staying on cycles close, which proves \eqref{eq:count12}.
\end{proof}
\clearpage
\subsection{Writing down the interface}
Each of the three small cycles carries one spatial orbit of 60 words. The map $G$ permutes the three orbits cyclically. On each one $G^3=\Sg^{45}$. On the large cycle $G=\Sg^{70}$. These statements can be checked by rotating the time rows at one vertex of each cycle and following the spatial edges to the rotated vertex. Spatial and temporal shifts commute. The periods are consequently
\[
               3\,\frac{60}{\gcd(60,45)}=12,\qquad
               \frac{168}{\gcd(168,70)}=12.
\]
On rings of sizes 60 and 168, respectively, there are 15 and 14 distinct time orbits of period twelve.

Here is an interface specified at time zero. Read each displayed group from left to right, concatenating the three lines of $L$.
\begin{center}\small
\begin{tabular}{@{}rl@{}}
$L$ & \code{11000101110110010110101111011011000101011100101101011011}\\
    & \code{01101100010100110101101111000111001100111101100101011011}\\
    & \code{00111001110110110110010101011001110100110110110110010011}\\[2pt]
$M$ & \code{1100111}\\[2pt]
$R$ & \code{010011110010110010110110110010111101100101100010111000111011}
\end{tabular}
\end{center}
On separate rings, every site of $L$ and $R$ changes during the twelve ticks (Theorem~\ref{thm:watch}). Yet the occupancy ratio stays at $97/168$ for $L$ and repeats $34/60,34/60,35/60$ for $R$.

Put $M$ at sites $0,\ldots,6$, repeat $L$ to its left and $R$ to its right:
\[
                  \cdots LL\,{\color{rust}M}\,RR\cdots.
\]
Here the first bit of $M$ comes from the departure vertex and the next six bits come from the internal vertices. Each vertex contributes the leftmost bit of its time-zero row. The seam stays in place because time rotation carries departure vertices to departure vertices at the same sites.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{join.png}
\caption{Thirteen rows of the infinite interface, with 84 sites visible on each side of $M$. The orange strip marks the seven sites of the join. The top and bottom rows agree.}
\label{fig:join}
\end{figure}

\subhead{A direct test}
Take $L^3MR^5$ and discard the two outer sites on each side at each update. After twelve steps the surviving window matches its initial contents. It contains the entire seam neighbourhood and at least one full period of each undisturbed tail. This verifies the example on $\Z$. Closing the displayed 175-site window into a ring inserts a second join, in the forbidden direction. Direct iteration now gives 841 transient steps followed by a cycle of length 770.
\clearpage
\section{Which rings support a given period?}\label{sec:sizes}
Let $\len_p$ be the set of ring sizes $n\ge3$ supporting a word of \emph{least} time period $p$ under $G$. Write $d\mathbb N$ for the positive multiples of $d$.

\begin{theorem}\label{thm:sizes}
The sets $\len_p$ through $p=12$ are as follows.
\begin{center}
\begin{tabular}{@{}rl@{}}
\toprule
$p$ & Admissible sizes $n$\\
\midrule
1 & All $n\ge3$\\
$2,5,6$ & None\\
$3,7,9,11$ & $p\mathbb N$\\
4 & $4a+9b$ with $a,b\ge0$ integers, $a+b>0$\\
8 & $16,28,32,44$--$46,48,56,59$--$64,72$--$82,84$ and every $n\ge87$\\
10 & $5\mathbb N$\\
12 & $60\mathbb N\cup168\mathbb N$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
Outside $p=1,4,8,12$ the graphs are disjoint unions of simple cycles, possibly empty. Their lengths give the listed multiples. The fixed words and Theorem~\ref{thm:twelve} handle 1 and 12.

For 4 and 8, iterate $H_0(v)=\{v\}$, $H_{j+1}(v)=\bigcup_{v\to w}H_j(w)$ up to $j=114$. At each length, test whether some $v$ belongs to $H_j(v)$. For 4, below 24 the positive hits are
\[
              4,8,9,12,13,16,17,18,20,21,22.
\]
Vertex 107910 has returns of lengths 4 and 24 through 27. Appending copies of the first return fills the tail from 24 onwards. The four numbers $24,25,26,27$ also lie in the displayed semigroup, which has exactly the listed smaller positive elements. For 8 the hits below 87 are as stated, and vertex 38794599619 has returns of length 28 and every length from 87 through 114. This covers every residue modulo 28. Vertex numbers are defined in Section~\ref{sec:verify}.
\end{proof}

\begin{corollary}
On rings of unrestricted size, and also on $\Z$, the least time periods missing from $G$ are precisely $2,5,6$.
\end{corollary}
\begin{proof}
The empty graphs exclude those periods even on $\Z$. The table supplies all other periods up to twelve. For $p\ge13$ write $p=3a+4b$ with $a,b\ge1$, since every integer at least six is a nonnegative combination of three and four. The cyclic word $(\w{110})^a(\w{1100})^b$ translates one step left without births. Its cyclic gap list has just one change from one zero to two, so its least spatial period is $p$.
\end{proof}

On $\Z$ there are uncountably many spatially aperiodic words of time period four or eight. In either large component a vertex has two outgoing edges within the component. Extend each to a return walk and repeat them to equal length. Concatenating the two walks in any bi-infinite order gives distinct paths, only countably many of which are periodic. At twelve, the aperiodic words form just twelve translation classes.
\clearpage
\section{When the ends do not meet}\label{sec:walls}
For an interval let $\tau(x)$ be the least $t\ge0$ for which $x(t+1)=x(t)$, or $\infty$ if there is no such time. Let $T_F(n,b)$ denote its maximum over initial words for table $F$ and left wall $b$. We will show that every interval settles. The useful coordinate is
\[
       J(x)=\max\bigl(\{j\in\{2,\ldots,n\}:x_{j-1}=x_j=1\}\cup\{0\}\bigr).
\]
It tracks the rightmost adjacent pair. The rightmost \emph{one} can move to the right by birth even while $J$ retreats.

\begin{lemma}\label{lem:front}
From time one onwards $J$ never increases. If $J=j\ge3$, its next value is $j-1$ or $j$ for $G$, and $j-1$ for $U$. While $J=j$ stays constant, the part strictly to its right settles in at most one step. This last assertion includes $j=0$.
\end{lemma}
\begin{proof}
Beyond $j$ the occupied sites are isolated. They stay and admit no births next to them. Adjacent births would require four consecutive zeros in the input, including the possible exterior zero, contrary to Lemma~\ref{lem:four}. If $j>0$, site $j+1$, when present, is empty and stays empty because $j$ sends left. Thus the suffix can only add isolated ones. Once it has filled every eligible site it stays put while $j$ remains fixed. The same reasoning works on the whole interval if $j=0$.

For $j\ge3$, site $j$ sends to $j-1$. Site $j-1$ sends to $j-2$ unless the rule is $G$ and $x_{j-2}=1$, in which case it sends to $j$. For $j=2$ reflection pins the pair and the other walls leave only site 1 occupied in the prefix.
\end{proof}

\subsection{The exact time for the constant table}
\begin{theorem}\label{thm:Utime}
For $n\ge2$ the all-zero word maximizes $\tau$ for $U$. Its value is
\[
 T_U(n,b)=
 \begin{cases}
 n+[n\text{ odd}] & b=\textup{\scshape A0},\textup{\scshape ST0},\\
 1 & b=\textup{\scshape R0C},\ n=2,\\
 n-[n\text{ odd}] & b=\textup{\scshape R0C},\ n\ge3 .
 \end{cases}
\]
Here brackets denote truth values.
\end{theorem}
\begin{proof}
Write $m=J(x(1))$. If $m=0$ the state settles by time two. Otherwise $J=2$ at time $m-1$. Under reflection it then settles by $m$, and under the other two walls by $m+1$. For $n\ge3$ this suffices when $m<n$. Direct evaluation gives the two-site answers.
\clearpage
Suppose $m=n$, as happens for the all-zero initial word. When the pair has retreated $k$ sites, let $S_k$ be the suffix to its right. This starts empty. At each retreat update the old suffix with an occupied site just outside it on the left and an empty right exterior, then prepend a zero. Thus $S_1=\w0$, $S_2=\w{00}$ and, by induction,
\[
              S_{2r+1}=\w0(\w{01})^r\quad(r\ge0),\qquad
              S_{2r}=\w{00}(\w{01})^{r-1}\quad(r\ge1).
\]
Indeed the odd suffix has no birth and the even suffix has a birth at its second site. At time $n-1$ the word is $\w{11}S_{n-2}$. For even $n\ge4$ the birth completes the suffix at time $n$ and the prefix has settled under every wall. For odd $n$ reflection already fixes the word. The two other walls leave $\w{10}S_{n-2}$, with one last birth at site three on the next tick. All earlier retreats change the state. This proves the formula.
\end{proof}

\subsection{Long runs under the bijective table}
For $G$ the pair can wait. We bound this waiting time by showing that long runs cannot keep forming in the interior.

\begin{lemma}\label{lem:run}
For $t\ge\lceil n/2\rceil$, no seven consecutive sites of the interval are occupied under $G$.
\end{lemma}
\begin{proof}
Here are two short local checks. First, for five consecutive output ones starting at $i\ge3$, with their nine input sites available, assume the central five inputs avoid $\w{0000}$. The only possible nine-bit inputs are
\[
\begin{array}{ccc}
\w{111110110}&\w{111111011}&\w{111111100}\\
\w{111111101}&\w{111111110}&\w{111111111}.
\end{array}
\]
To obtain the list apply \eqref{eq:G} at positions 3 to 7 in each of the $2^9$ words. Missing inputs at the right edge are read as zeros. Thus five or more output ones starting at $i\ge3$ force an equally long run starting at $i-2$ one tick earlier, by overlapping five-site tests. This applies at all output times $t\ge2$.

Second, at times $t\ge2$ the first six sites cannot all be occupied. For each length $6,7,8$ prepend a zero to the input. Append a zero as well when the length is below eight. Skip words containing $\w{0000}$ after this padding. Apply each wall and test the first six output bits. None gives six ones. The eight-site test covers every longer prefix, since no more distant input affects the first six sites.

At $t\ge3$ a run of seven cannot start at 1, or at 2 since sites 3 to 8 would force a previous full six-site prefix. Trace any other seven-site run backwards by two sites per tick. At most $\lfloor(n-7)/2\rfloor$ steps bring it to one of those starts. For $n\ge7$, $3+\lfloor(n-7)/2\rfloor\le\lceil n/2\rceil$. The smaller intervals are immediate.
\end{proof}
\clearpage
\begin{theorem}\label{thm:Gtime}
For every one of the three walls and every $n\ge2$,
\[
             n-3\ \le\ T_G(n,b)\ \le\ \left\lceil\frac{7n}{2}\right\rceil .
\]
\end{theorem}
\begin{proof}
After $\lceil n/2\rceil$ steps consider $J=j\ge7$. By Lemma~\ref{lem:run} the run ending at $j$ has length $\ell\le6$ and starts at $a>1$. If $\ell=2$ the pair retreats immediately. For $\ell=3$ it holds for one tick and the terminal length becomes two. For $4\le\ell\le6$ the left endpoint sends left, the interior sends right and the last site sends left. Site $a+1$ becomes empty, and the new terminal length is $\ell-2$. Thus each such $j$ costs at most three ticks including the retreat.

For $2\le j\le6$ we can finish inside the prefix $[1,j]$. Site $j+1$ is zero when present and sends nothing, so cutting there has no effect while $J=j$. For each word of length $j$ ending in $\w{11}$ with no $\w{0000}$ after padding, iterate until the prefix fixes or $J$ drops. Count only ticks with a changed prefix and unchanged $J$. The maxima are
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Left wall & $j=2$ & $3$ & $4$ & $5$ & $6$\\
\midrule
\textup{\scshape A0} &0&1&1&2&2\\
\textup{\scshape ST0}&0&0&1&2&2\\
\textup{\scshape R0C}&0&1&2&2&3\\
\bottomrule
\end{tabular}
\end{center}
These are tests of at most sixteen words per entry. The only prefixes that fix before a drop are $\w{11}$ under reflection and $\w{111}$ under retention. Allow one drop per value of $j$ and one final tick for the suffix. For $n\ge6$ this gives
\[
     T_G(n,b)\le \lceil n/2\rceil+3(n-6)+14+1
                          \le \lceil 7n/2\rceil.
\]
For $2\le n<6$ use one initial tick, the columns through $n$ with one drop each, and one final tick. Finally, from the full word $J$ starts at $n$ and falls by at most one at each step while it exceeds three. No fixed word has $J>3$.
\end{proof}

\subhead{A stronger bound to look for}
The bound above pays separately for removing long runs and for every subsequent pause. Both can happen in the same time interval. The empty 16-site interval with reflection takes 35 steps, ruling out $2n+1$. In the census through $n=22$ the maximum never exceeds $2n+3$. Is there an absolute constant $c$ such that $T_G(n,b)\le 2n+c$?
\clearpage
\subsection{What the walls keep}
\begin{corollary}\label{cor:wall}
Under either table every fixed interval word is a maximal independent set of the path, with the following additional possibilities. All empty sites must still have an occupied neighbour.
\begin{itemize}
\item Under reflection the unique nonsingleton run may be a prefix $\w{11}$.
\item For $G$ under retention it may be a prefix $\w{111}$.
\end{itemize}
In particular no interval has a nontrivial cycle.
\end{corollary}
\begin{proof}
Every undominated empty site would fill. Lemma~\ref{lem:front} and the small-prefix checks in Theorem~\ref{thm:Gtime} force the two exceptional prefixes, with no further adjacent pair. In a fixed word the long-run lemma applies at every time. Conversely those prefixes sustain themselves and send no signal to the right. Isolated ones stay and domination excludes all births.
\end{proof}

Let $M_0=M_1=1$, $M_2=2$. Splitting a maximal independent set according to whether the first site is occupied gives $M_n=M_{n-2}+M_{n-3}$ for $n\ge3$. An allowed exceptional prefix of length $r$ contributes one further word at $n=r$, and $M_{n-r-1}$ further words at $n>r$ since a separating zero follows the prefix. At $n=22$ the three counts for $G$ are consequently 465, 616 and 665.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.405\linewidth}
\includegraphics[width=\linewidth]{wall.png}
\end{minipage}
\hfill
\begin{minipage}[c]{.545\linewidth}
\centering
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
 & \multicolumn{3}{c}{$T_G$} & \multicolumn{3}{c}{$T_U$}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
$n$& A & ST & R & A & ST & R\\
\midrule
6 &9&6&13&6&6&6\\
10&17&15&20&10&10&10\\
14&26&23&29&14&14&14\\
18&33&32&37&18&18&18\\
19&36&36&37&20&20&18\\
22&42&41&45&22&22&22\\
\bottomrule
\end{tabular}

\medskip
\raggedright
The columns abbreviate absorption, retention and reflection. Each entry is the largest settling time among all $2^n$ initial words. The interval may still change after the last retreat of the pair.
\end{minipage}
\caption{Left, the initially empty interval of length 22 under $G$ and reflection. Orange tracks $J$ when it is positive. The bottom row is the first fixed state, at time 45. Right, selected maxima from the exhaustive census.}
\label{fig:wall}
\end{figure}

\subhead{Back to the cut}
The ring of Figure~\ref{fig:cut} can sustain a clock of length 817. On the same nineteen sites, even the worst initial word and worst of the three walls sustain motion for only 37 steps. A pair that crosses the cut on a ring can return from the other end. On an interval the coordinate $J$ records the loss of that possibility.
\clearpage
\section{Can one site tell whether the line settles?}\label{sec:watch}
On $\Z$ a trajectory \emph{settles locally} if each site eventually stops changing. The stopping times may be unbounded. For an interval $I$ of consecutive times let $V_i(I)$ count the flips of site $i$ between successive times in $I$.

\begin{theorem}\label{thm:watch}
For either table the entire line settles locally if even one site eventually stops changing. More precisely, for every finite $I$ and $1\le |d|\le2$,
\[
       V_{i+d}(I)+1\le c_F\bigl(V_i(I)+1\bigr),
       \qquad c_G=6,\quad c_U=4 .
\]
\end{theorem}
\begin{proof}
First keep the central bit constant at $b$ throughout $I$. Set $w=5+2b$. For each of the $2^{w+8}$ input words, take the central $w$ bits at times zero, one and two, obtaining $(a,h,k)$. Keep triples whose three central bits are $b$. As in Section~\ref{sec:graph}, form the edges $(a,h)\to(h,k)$. Actual time histories give paths in this graph. For each $d$ give vertex $(a,h)$ weight $[a_d\ne h_d]$, indexing rows about zero. The sum of vertex weights counts flips at offset $d$.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Table & $b$ & $w$ & Vertices & Edges & Loops & Maxima at $-2,-1,1,2$\\
\midrule
$G$&0&5&25&51&5&$(2,3,1,2)$\\
$G$&1&7&194&507&12&$(5,5,4,5)$\\
$U$&0&5&15&18&3&$(2,3,1,1)$\\
$U$&1&7&111&174&5&$(3,1,2,3)$\\
\bottomrule
\end{tabular}
\end{center}
Here is the finite check. Delete the loops, which repeat vertices of weight zero. Repeatedly remove a vertex of indegree zero. In all four cases this exhausts the graph. In removal order assign each vertex its weight plus the maximum score of its predecessors, taking the empty maximum as zero. The table gives the largest scores. Intervals of one or two times have at most one flip directly.

Now split $I$ into $V_i(I)+1$ constant runs at $i$. Each permits at most $c_F-1$ flips at $i+d$, with at most one more per cut. This proves the inequality. Finitely many flips at one site thus imply finitely many at every site by induction on distance. The limit is fixed by locality.
\end{proof}

\subhead{An exact test for $U$}
The line settles locally under $U$ if and only if the starting positions of $\w{110}$ in the \emph{time-one row} are bounded above. Each such triple moves left intact, so unbounded starts deliver both bits to every site arbitrarily late. Otherwise the right tail is full or independent. A full ray advances left at each tick. On an independent right tail at time one, isolated ones sufficiently far right stay forever. Indeed, no adjacent births are possible by Lemma~\ref{lem:four}, and the rightmost pair, if present, retreats by one site as in Lemma~\ref{lem:front}. The theorem now applies.

For $G$ a full left ray stays full by \eqref{eq:G}, recovering the local convergence result of Paper~I. For both tables, on a ring or on $\Z$, every site changes on any nontrivial cycle.

\subhead{One vacancy, two limits}
Start with a single vacancy at zero. Under $U$ it moves left by one site per tick, so the local limit is full. Under $G$, Paper~I gives the vacant sites at $t\ge1$ as $\{1,3,\ldots,2t-1\}\cup\{2t\}$. The limit is full on the left and alternating on the right. Both trajectories settle locally and both keep moving forever.
\clearpage
\section{Verification and further questions}\label{sec:verify}
All finite calculations use integers. See \code{papers/02/README.md} for the source and data. With Python and NumPy installed, run these commands from the repository root to verify the tables and redraw the lattice panels.
\begin{quote}\small\ttfamily
python papers/02/reproduce.py --independent\\
python papers/02/figures.py
\end{quote}

\subhead{What to verify}
The file \code{edges.csv} records every edge of every $\E_p$ in the survey. A four-column vertex $b$ is encoded by the integer
\[
          \sum_{t=0}^{p-1} 2^{5(p-1-t)}\sum_{i=0}^{3}2^i b_{t,i}.
\]
The unused fifth bit separates rows. In \code{graphs.json} we give the sizes at successive pruning rounds, the simple cycles as binary words, the return witnesses for periods four and eight and the twelve paths in Figure~\ref{fig:twelve}. The file \code{counts.csv} gives \eqref{eq:trace} through ring size 120.

A second construction uses four consecutive rows, computing all $2^{17}$ initial words by direct signal transport. This gives 1,334 allowed quadruples. It uses the same overlap and pruning routines. At period twelve the number of stacks before pruning falls from 1,964,880 to 550,710. The final labelled edge sets agree at every tested period. A further check iterates every ring state for $3\le n\le19$ and compares the least-period counts with \eqref{eq:trace}. This test also checks the fixed basins. The interval census covers all states for $2\le n\le22$, with a maximizing word for each entry in \code{walls.csv}. The local checks of Sections~\ref{sec:walls} and~\ref{sec:watch} are recorded in \code{local.json}.

\subhead{Questions beyond twelve}
For every $p\ge13$ the construction in Section~\ref{sec:sizes} fits a clock of period $p$ on $p$ sites. How much smaller can a ring be? Is $p/\min\len_p$ unbounded as $p$ varies? A different question concerns interfaces. Can a clock support a chain of three distinct periodic tails connected by two freely separated joins?

\end{document}